\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\newcommand{\papertitle}{Cubic extremizers of the symmetric decagon centering gap}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{17 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For an origin-symmetric planar decagon \(K\) near an affine-regular
hexagon, write \(h\) for the linear Banach--Mazur distance excess and
\(W-V\) for the centering gap of the vertex index. Conditional on
specified predecessor results, we classify the sequences attaining
\(h^2/4+((36+35\sqrt2)/48)h^3+o(h^3)\). Their true-distance charts
approach one normalized profile. They may exceed the exact finite
centered orientation switch by only \(o(h^2)\). An overshoot of \(t h^2\)
on an explicit family lowers the cubic coefficient by
\(3(1+\sqrt2)t/2\) for \(t>0\). A quantitative estimate bounds the
profile deviations and the scaled overshoot by the cubic shortfall
plus an error of order \(h\).
\end{abstract}

\PaperAssuranceStatus{The classification is provisional. AI reviewers
examined the proof note and manuscript. Exact finite checks cover selected
identities and feasibility of centered trial enclosures. The classification depends on earlier provisional
results and on continuous arguments about the actual minima. These
arguments and their premises require further verification before the
classification can be treated as established. Qualified human
mathematical examination and formal proof verification are undocumented.}

\section{Setting and result}\label{sec:setting}

Let \(N_K(p)=\inf\{t>0:p\in tK\}\) for an origin-symmetric planar convex
body \(K\) with interior. The vertex index \(V(K)\) is the infimum of
\(\sum_i N_K(p_i)\) over finite point sets with \(K\subset\conv\{p_i\}\)
\cite{bl}. For \(W(K)\) the enclosure is an origin-centered
parallelogram. We write \(\operatorname{cost}_K(P)\) for the sum of the
gauges of the actual vertices of an enclosing polygon \(P\). Set
\[
 \begin{gathered}
 H=\{(x,y): |x|,|y|,|y-x|\le1\},\\
 \delta(K)=\inf\{\rho-1:H\subset LK\subset\rho H,\ 
              \rho\ge1,\ L\in{\rm GL}(2,\R)\}.
 \end{gathered}
\]
All maps in this distance are linear. We use \(h=\delta(K)>0\) and the
constants
\[
 \begin{gathered}
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad s_0=2-r,\quad \tau=1/T,\\
 B=T/2,\quad \beta_*=r/3,\quad c_*=(36+35r)/48.
 \end{gathered}
\]
Set \(a_\beta=(9+8r)/4+G\beta/2\), \(b_\beta=33/4-5r+s_0\beta/2\),
\(a_*=a_{\beta_*}\), \(b_*=b_{\beta_*}\), \(d_a=a_\beta-a\) and
\(d_b=b_\beta-b\). Write \(x_+=\max\{x,0\}\).

\begin{theorem}\label{thm:main}
Assume the premises below. A sequence of genuine origin-symmetric
decagons with \(h\to0^+\) satisfies
\[
 W-V=h^2/4+c_*h^3+o(h^3)
\]
if and only if it admits charts in the sense of \S\ref{sec:chart}
on a full tail with
\begin{equation}\label{eq:class}
 (g,\beta,a,b,\eta,\zeta)\to(1,\beta_*,a_*,b_*,0,0),
 \qquad
 (\beta-\beta_{\rm c}(h,g,a,b,\eta,\zeta))_+=o(h^2).
\end{equation}
The function \(\beta_{\rm c}\) is the exact centered switch of
\S\ref{sec:switch}. For each fixed \(L<\infty\), on a sufficiently
small fixed chart box the two-sided estimates of
Lemma~\ref{lem:deficit} hold with common constants for
\(0<h=\delta(K)<h_0\), \(W(K)>V(K)\) and \(g\ge1-Lh\). The
overshoot tolerance is sharp by the true-distance family in that section.
\end{theorem}

The sharp cubic bound \cite{sc} controls the value of the gap. To
classify extremizers we must account for the competing orientation at
the finite scale. We first prove its minimum is centered under the
simultaneous chart perturbations. The two analytic centered costs
then determine a finite switch. A strict lower bound transferred from
one reference family excludes the third orientation. The deficit
splits into the losses within the diagonal orientation and the
amount by which the competing centered cost improves its centered
value. The latter loss controls the distance beyond the finite switch.
After orientation zero is excluded, the three-branch mechanism is
\[
 W-V=\min\{W_d-V_d,\,(C-V_d)_+\},
\]
where \(V_d,W_d\) are the diagonal local values and \(C\) is the
common competing local value. Section~\ref{sec:global} proves this
identity for the actual global minima.

\paragraph{Conditional premises.}
The following are results or proof comparisons from the author's
provisional unrefereed preprints. The cited passages specify the imported
scope. Their complete proofs are taken as premises here.
\begin{description}
\item[H1.] \(V(H)=W(H)=3+2r\) and the lower cost bound six for genuine
enclosing pentagons of \(H\) \cite[Theorem~1.1 and \S5]{hex}.
The value of \(V(H)\) corrects the hexagon equality assertion in
\cite[abstract and Remark~2 after Theorem~4.1]{bl}. The triangle bound
comes from the proof of \cite[Lemma~2.2]{hex}.
\item[H2.] Complete classification of the minimizing quadrilaterals
of \(H\), including endpoints and symmetry images
\cite[Lemma~3.1]{oct}.
\item[Chart and metric.] The bounded chart extraction with a diagonal
global unrestricted optimizer in \cite[\S2]{sc}, at the scale \(h=\delta\).
The exact chart and the six necessary metric rows are from
\cite[\S3]{sc}.
\item[Local diagonal comparison.] The actual-enclosure lower comparison,
clipping, true attainment and uniform cubic expansion of the local
costs in \cite[\S4, especially (4.1)]{sc}. We specify its application
before global orientation selection in \S\ref{sec:switch}.
\item[Reference family.] The true-distance construction for \(g=1\) on
bounded controls and a compact \(\beta\)-interval, and the strict
orientation-zero comparison
\cite[\S\S3.1--3.2 and \S6]{orientation}. Its per-enclosure input is
\cite[\S3.2, (11)--(12), and Proposition~4.1, (15)]{nl}.
The local competing comparison
below adapts the proof of \cite[Lemma~4.1]{orientation}.
\end{description}

\section{Exact charts and local branches}\label{sec:chart}

An admissible chart is a linear normalization of the actual decagon
with the ordered half-cycle \(e_1,v,e_2,z,w\), continued by their
negatives, and all consecutive turns strict. Here \(e_1=(1,0)\),
\(e_2=(0,1)\), \(v=(A,D)\), \(z=(-s,y_z)\), and
\[
 \Gamma=G-ah,\qquad w=(-U,J),\quad U=1-gh,\quad J=\Gamma gh.
\]
At the \emph{true} scale \(h=\delta(K)\) the points are given by
the exact chart of \cite[\S3]{sc}. With
\(\sigma=s_0+(b+s_0-\beta\tau)h\), its formulas are
\[
 \begin{gathered}
 U_y=1+\beta h-\beta h^2/\sigma,\qquad
 d=\frac{\Gamma h U_y}{1+\Gamma\beta h},\qquad
 M=\begin{pmatrix}1+h&\beta h\\ d&U_y\end{pmatrix},\\
 v=M^{-1}\begin{pmatrix}1-h^2/(1-d)+\eta h^2\\1+h\end{pmatrix},
 \qquad
 z=M^{-1}\begin{pmatrix}-\sigma\\1+h-\sigma\end{pmatrix}
      +\begin{pmatrix}0\\\zeta h^2\end{pmatrix}.
 \end{gathered}
\]
We allow the linear and symmetry choices of \cite[\S\S2--3]{sc}.
The nominal \(M\) is a coordinate formula. Admissibility concerns the
actual vertices, their order and their true \(h\), and allows optimizing
sandwich maps different from \(M\). It is defined before any global
minimizer is selected. Formula evaluations for the switch will also
use the analytic continuation of these expressions in the controls.

The diagonal orientation has radial vertices close to the line through
\(v\), and the competing orientation to the line through \(w\).
Orientation zero is the remaining class from H2. Local comparisons
are made in neighborhoods of the complete limiting segments of H2,
including their endpoints and symmetry copies. The two scalar diagonal
values \(V_d,W_d\) will be used as local minima, and \(C\) as the
common local minimum in the competing orientation.

\section{The exact competing minimum}\label{sec:comp}

Write \(\mathcal B_\epsilon\) for the compact box in which each of
\(g,\beta,a,b,\eta,\zeta\) differs by at most \(\epsilon\) from
its value in \eqref{eq:class}. Restrict to admissible actual
decagons in this box. The limiting equality segment is
\[
 \mathcal S=\{(Q,S,0,0):Q,S\in[1,r],\ Q+S=T\}.
\]
An outer collar permits \(Q,S\in[1-\rho,r+\rho]\),
\(|Q+S-T|\le\rho\) and \(|y|,|Y|\le\rho\).
We choose \(\epsilon,\rho>0\) and then \(h_0>0\) below.
They are fixed for the entire segment, including both endpoints.
The proof of \cite[Lemma~4.1]{orientation} uses the actual side
forms of \((-e_1,w),(e_1,v),(w,z)\) and anchor incidences at \(e_2,v\).
The exact vertex order makes these sides supporting for the
simultaneously perturbed body. The three forms, normalized to one,
have limits \((-1,1/G),(1,0),(-1,1)\) uniformly on the box.
The first is exact with second coordinate \(1/(G-ah)\) and the
second is \((1,(1-A)/D)\).

Write \(\vartheta=1/(G-ah)\), \(q=(-Q+\vartheta y,y)\), \(t=(S-\vartheta Y,-Y)\), \(Z=Q+S\). The actual gauges of these two vertices are bounded below by \(Q+E_Q(y),S+E_S(Y)\), where
\[
 E_Q(y)=\max(0,-a_h y,b_h(y-QJ)),\quad
 a_h=\vartheta+(1-A)/D,\quad b_h=\vartheta n_{\ell,x}+n_{\ell,y}.
\]
Here \(n_\ell\) is the support form of the actual side \(wz\), normalized to one. Evaluate the first and third supports and the negative of the second at \(q\), using \(q=Qw\) at \(y=QJ\). Origin symmetry gives the bound at \(t\). The limits of \(a_h,b_h\) are \(1/G,1-1/G\), since \(n_\ell\to(-1,1)\).
The finite forms used here are
\[
 n_s=(-1,\vartheta),\quad n_0=(1,(1-A)/D),\quad
 n_\ell=\frac{(y_z-J,\ s-U)}{sJ-Uy_z}.
\]
Their three contributions to the gauge at \(q\) are exactly
\[
 n_s q=Q,\qquad -n_0q=Q-a_hy,\qquad
 n_\ell q=Q+b_h(y-QJ).
\]
The denominator of \(n_\ell\) tends to \(-\tau\). Thus all these
formulas and their first derivatives have common bounds on the
chosen box and collar.

The two inequalities for the first upper star \(p=(p_x,p_y)\) from the anchor points \(e_2,v\) are
\[
 (y-1)p_x+(Q-\vartheta y)p_y\ge Q-\vartheta y,\qquad
 (D+Y)p_x+(S-A-\vartheta Y)p_y\ge DS+(A-D\vartheta)Y .
\]
Let \(\ell_1,\ell_2\) be the two row vectors in these inequalities
and let \(\Delta=\det(\ell_1,\ell_2)\).
For \(n_1=(n_x,1)=((1-D)/A,1)\), the exact dual weights are
\[
 \lambda_1=\frac{n_x\ell_{2,y}-\ell_{2,x}}{\Delta},
 \qquad
 \lambda_2=\frac{\ell_{1,x}-n_x\ell_{1,y}}{\Delta}.
\]
Thus \(n_1=\lambda_1\ell_1+\lambda_2\ell_2\).
At \(h=y=Y=0\), the rows are \((-1,Q),(1,S-1)\),
\(\Delta=1-Z\), and \(\lambda_1=\lambda_2=1/(Z-1)\).
Choose the outer collar and box sufficiently small to have
\[
 |\Delta|\ge r/2,\qquad \lambda_1,\lambda_2\ge1/(2r).
\]
Multiplying the necessary inequalities by these positive weights
proves that \(n_1p\) is at least its value at their tight intersection.
For the opposite star, replace \(p\) by its negative and exchange
\((Q,y)\) with \((S,Y)\). This supplies both star bounds on the
same collar.

Let \(F_*(y,Y)\) be the sum of these two tight star values.
At zero, the first tight star has coordinates
\((Q/(Z-1),Z/(Z-1))\). Implicit differentiation of its two rows
gives
\[
 \partial_y(n_1p_*)=\frac{1/G-Q}{(Z-1)^2},\qquad
 \partial_Y(n_1p_*)=\frac{S-1+1/G}{(Z-1)^2}.
\]
Add the opposite star with \(Q,S\) exchanged. For every point
of the full segment \(\mathcal S\), this yields
\[
 \partial_yF_*=\partial_YF_*=
 \frac{2/G-1}{(Z-1)^2}.
\]
Define the lower objective
\(\mathcal L=Z+E_Q(y)+E_S(Y)+F_*(y,Y)\).
Since \(a_h,b_h,J\) are positive for small positive \(h\), its
three transverse pieces are as follows. The table lists the
limiting derivative at \(Z=T\) and a common finite bound, with
\(\kappa=(1/2-1/G)/2>0\).
\[
\begin{array}{c|c|c|c}
 \text{range of }y & E_Q(y)&
 \text{limiting }\partial_y\mathcal L&
 \text{finite }\partial_y\mathcal L\\ \hline
 y<0&-a_hy&-1/2&\le-\kappa\\
 0<y<QJ&0&1/G-1/2&\le-\kappa\\
 y>QJ&b_h(y-QJ)&1/2&\ge\kappa
\end{array}
\]
The same table holds for \(Y\) with \(QJ\) replaced by \(SJ\).
At a boundary use the two one-sided derivatives. Continuity of
the tight star systems over the compact segment permits the
finite derivative bounds simultaneously for both coordinates.
Choose the outer collar with these bounds first, then an inner
collar whose coordinate segments to \(QJ,SJ\) stay in the outer
one. Finally reduce \(h_0\) so \(QJ,SJ=O(h)\) lie in its interior.
Sequential integration gives
\(\mathcal L(y,Y)\ge\mathcal L(QJ,SJ)\).
This proves the lower comparison for every actual enclosure in
the inner collar using only its necessary support inequalities.

Put \(u=A/U\), \(v_*=D+Ju\), \(k=v_*-1\). In the basis \((-w,e_2)\) the radial vertices after clipping are \(-Qe_1,Se_1\) and the upper intersection is \((Q(p_y-1),p_y)\) with \(p_y=v_*Z/(Z-u+kQ)\). The selected gauge is \((-k/u,1)\). The two denominators \(d_R=Z-u+kR\) for \(R=Q,S\) have fixed sum and are positive. At fixed \(Z\) the excess of the tight lower objective above its centered value is
\[
 \frac{v_* Z^2 k^2(Q-S)^2}{u\,d_Q d_S(d_Q+d_S)}\ge0 .
\]
This follows by adding the two star values and taking the difference of the reciprocals from their value at equal denominators. Also \(k/h=gG-T-\beta+O(h)>0\) near the limiting profile. Strictness persists on the chosen box. At \(Q=S\approx B\), the four anchor side incidences are exact with limiting interior weights, the radial gauges equal their scales, and the four turns are strict. The nonselected vertices \(\pm e_1,\pm z\) have strict limiting
slack. Here \(B>1\) puts \(\pm e_1\) in the interior of the
enclosure, and each of \(\pm z\) lies between one of those interior
points and an anchor on the limiting hexagon edge. More explicitly,
the limiting radial points are \(\pm(B,0)\), and the stars are
\(\pm(T/(2r),T/r)\). Each anchor \(e_2,v\) has positive side
weights \(1/T,r/T\). Also
\(z_0=s_0(-e_1)+\tau e_2\).
The limiting selected star value is \(T/r\), while the absolute
values of the other limiting forms are at most \(T/(2r)\).
After shrinking the box and \(h_0\), the selected forms at the
two stars exceed all competitors by at least \(T/(4r)\).
The anchor weights, strict turns and nonanchor containment
therefore persist. These finite tests show that the centered
construction attains the lower bound. It gives the common local
minimum for \(V\) and \(W\).

\section{Closed scalar formulas and the moving centered switch}\label{sec:switch}

For a scalar objective \(PZ+RZ/(cZ-u_0)\) near \(Z=T\), its minimum is
\[
 \mathcal J(P,R,c,u_0)=(\sqrt{Pu_0}+\sqrt R)^2/c,\qquad
 Z_{\rm opt}=(u_0+\sqrt{Ru_0/P})/c .
\]
Here \(P,R,c,u_0>0\) and \(cZ-u_0>0\), verified uniformly near the limiting constants \(1,2,1,1\). The competing minimum is
\begin{equation}\label{eq:c}
 C=\mathcal J\left(1-\frac{k^2}{u(v_*+1)},\frac{4v_*}{v_*+1},\frac{v_*+1}{2},u\right)
\end{equation}
by the preceding comparison and the scalar calculation in \cite[Lemma~4.1]{orientation}.

For the centered diagonal minimum put
\[
 \theta=\frac{1-y_z}{s},\quad c_d=\frac{A+D}{2},\quad
 x_d=\frac{(A-D)(D-\theta A)}{2c_d}.
\]
The diagonal upper star formula in \cite[\S4]{sc} at \(Q=S=Z/2\) gives
\[
 F(Z/2,Z/2)=Z+
 \frac{(D+\theta A)Z+(A-D)(D-\theta A)Z^2/2}{c_d Z-1}.
\]
Division of the quadratic term gives
\begin{equation}\label{eq:wd}
 W_d=\mathcal J(1+x_d,D+\theta A+x_d,c_d,1).
\end{equation}
The local lower comparison underlying this formula is
\[
\begin{gathered}
 p(Q,S)=\frac{(AS((A-D)Q-1),\,DQ(1+(A-D)S))}{AQ+DS-1},\\
 n_u=(-\theta,1),\qquad
 F(Q,S)=Q+S+n_up(Q,S)+n_up(S,Q),\\
 \mathcal R(Q,Z)=(y_z,s)\cdot p(Q,Z-Q),\qquad Z=Q+S .
\end{gathered}
\]
The form \(n_\ell\) in \S\ref{sec:comp} satisfies
\(n_u-n_\ell=k_h(y_z,s)\), with
\(k_h/h=(T/s_0-Tg)/\tau+O(h)>0\) on the small profile box.
Writing \(\mathcal E\ge0\) for the source's sum of absolute
transverse errors and nonnegative anchor residuals, the imported
per-enclosure estimate is
\[
\begin{aligned}
 \operatorname{cost}_K(P)\ge F(Q,S)
 &+k_h\{(-\mathcal R(Q,Z))_++(-\mathcal R(S,Z))_+\}\\
 &+c_{\rm err}\mathcal E,\qquad c_{\rm err}>0 .
\end{aligned}
\]
The source fixes \(c_{\rm err}\) uniformly on its compact collar.
Changes of the gauge hinges under reset cost \(O(h)\mathcal E\).
Reduce \(h_0\) so their constant times \(h\) is at most
\(c_{\rm err}/2\). This preserves a positive residual allowance.
The proof
of \cite[\S4]{sc} first compares each nearby actual enclosure with the
radial cost by the two anchor matrices and the positive allowance for
transverse and anchor errors. At \(h=0\) the dual weights and radial
transverse penalties have strict margins on the full equality segment,
and the selected star derivatives cancel. The extra facet difference
is of order \(h\), with leading coefficient
\((T/s_0-Tg)/\tau>0\) near \(g=1\). The split determinant has a
coefficient comparable to \(gh\). Its repair by a radial scale change
\(O(\mathcal E/h)\) costs only \(O(h)\mathcal E\), which the positive
allowance absorbs. Here \(\mathcal E\) is the sum of the transverse
displacements and anchor residuals in the source. The centered
comparison follows directly from that actual-enclosure inequality.
For a centered enclosure the two raw radial scales are equal, so
specialize to \(Q=S=Z/2\). Both cap and gauge thresholds are strictly
slack there. The hinge terms vanish, and the nonnegative transverse
and anchor allowance leaves the lower cost \(F(Z/2,Z/2)\).
For completeness, put \(C_h=\Gamma/(\Gamma A-D)\) and let
\(Q_g(Z)\) be the root of \(\mathcal R(Q,Z)=0\). At the limit,
\[
 C_h=r,\qquad Q_g(T)=1,\qquad
 B-1=r-B=(r-1)/2 .
\]
At centered radii near the scalar optimum all three quantities
\(Q-1,C_h-Q,Q-Q_g(Z)\) are therefore at least
\(\mu=(r-1)/4>0\), uniformly after shrinking the box.
The selected star gauges obey
\[
 \mathcal R(Z/2,Z)\ge \frac{B(s_0-\tau)}{2r}>0,\qquad
 n_up-n_\ell p=k_h\mathcal R(Z/2,Z)>0 .
\]
At \(h=0\) their gap from all the other absolute support forms
is at least \((1-1/G)B/r>0\). Halving this constant gives a
common finite gap from those forms for small \(h\). This lists
both the near-tied gauge comparison and the other strict
comparisons. Centering makes the two raw scales equal before
the lower estimate is used, so the centered comparison requires
no cap repair. The centered construction attains the lower cost
at the stationary radius.
This is also the centered conclusion in the final paragraph of
\cite[Lemma~5.1]{orientation} for \(g=1\). The argument just given
applies the inequality from \cite[\S4]{sc} to the simultaneous chart.
The source's clipped radial construction attains the
unrestricted local lower bound. These strict limits persist on a
fixed small box, including \(g\) just below one. The smooth
stationary radii and cap and gauge roots used in the expansion have
nonzero limiting denominators and implicit derivatives there.
Thus the comparison gives \(W_d\) in \eqref{eq:wd}, the clipped
local \(V_d\) of \cite[\S4]{sc}, and the uniform remainder of its
(4.1) on this box. The hypotheses through comparison and attainment
are local. Global diagonal optimality enters separately in necessity.

The expressions \eqref{eq:c}–\eqref{eq:wd} are real analytic in \(h,g,a,b,\beta,\eta,\zeta\) on a fixed neighborhood of the profile after setting \(h=0\) by continuity. Their difference vanishes at \(h=0\) and
\[
 C-W_d=Bh\,[r(2-g)-3\beta]+O(h^2).
\]
This is the first-order competing comparison in \cite[\S4]{sc}, unchanged by optimizing the two scalar radii because their limiting stationary parameter is \(T\), and \(W_d-V_d=O(h^2)\). Alternatively differentiate \eqref{eq:c} and \eqref{eq:wd}. Hence \((C-W_d)/h\) extends analytically, with \(\beta\)-derivative \(-3B\) at \(h=0\). The implicit function theorem gives the unique root \(\beta_{\rm c}\) there, with
\begin{equation}\label{eq:lambda}
 \beta_{\rm c}=r(2-g)/3-h\,\Lambda(g,a,b,\eta,\zeta)+O(h^2),\qquad
 \Lambda=-[h^2](C-W_d)\big|_{\beta=r(2-g)/3}/(3B).
\end{equation}
In particular the mean value theorem gives the \emph{exact-sign} comparison
\begin{equation}\label{eq:sign}
 C-W_d=(3B+O(h))h(\beta_{\rm c}-\beta).
\end{equation}
These are analytic scalar formulas when evaluating the switch, even if varying \(\beta\) with all other entries held fixed takes a formal chart outside the true-\(h\) domain. The classification applies \eqref{eq:sign} only at the actual chart of the body.

The coefficient \(\Lambda\) is exactly affine in the four contact controls,
with sensitivities
\begin{equation}\label{eq:sensitivity}
 \Lambda=\Lambda(g,a_*,b_*,0,0)
   +\frac{r-g}{3}(a-a_*)
   +\frac{r}{3s_0^2}(b-b_*)-\eta-\frac T3\zeta .
\end{equation}
Indeed \([h^2]A\) varies by \(\eta\), \([h^2]D\) by \(a\), and
\([h^2](1-\theta)\) varies by \(-a-b/s_0^2+\zeta/s_0\).
The last assertion results from \(s=s_0+bh+O(h^2)\) and the rational \(z\) map of \cite[\S3]{sc}. This gives \([h^2](y_z+s-1)=Tb+s_0(-a-GT\beta)+\beta\tau/s_0+\zeta\), with \(\tau=r-1\). At \(h=0,Z=T\) the partial derivatives of \eqref{eq:wd} with respect to \(A,D,\theta\) are \(-B,-B,T/r\). Those of \eqref{eq:c} with respect to \(u,v_*\) are \(2B,-B\), and \(J=\Gamma gh\) contributes \(-ga h^2\) to \(v_*\). Thus the sensitivities of \([h^2](C-W_d)\) are \(B(g-r),-Br/s_0^2,3B,BT\), giving \eqref{eq:sensitivity}. \cite[\S\S5.3--6]{orientation} gives \(\Lambda(1,a_*,b_*,0,0)=(910+709r)/432\). This follows also from \eqref{eq:c}–\eqref{eq:wd} and is replayed exactly. Taking \(g=1\), \(a=a_*+\sqrt h\), \(b=b_*+\sqrt h\), and \(\eta=\zeta=0\), gives the published square-root correction \((1/3+5r/6)\sqrt h\) to the scaled threshold, up to \(O(h)\). Using \(a_\beta,b_\beta\) in place of \(a_*,b_*\) along that path changes the threshold by only \(O(h)\) in the scaled variable.

\section{Localization and exclusion of the third orientation}\label{sec:global}

On a fixed small box the diagonal centered trial costs \(3+2r+O(h)<6\).
Each extreme vertex of an enclosure has gauge at least one. Hence
enclosures of cost below six have at most five extreme vertices.
The common inball and outer radius make bounded-cost sequences
precompact and give local uniform convergence of the gauges.
A sequence approaching either infimum has limiting cost at most
\(3+2r\). A redundant limiting vertex can be deleted at a saving
of at least one, contradicting H1. The triangle bound and the
five-vertex part of H1 leave four vertices. H2 localizes these
quadrilaterals to the three complete equality segments and their
symmetry images. Centering is closed at four distinct limiting
vertices. Small fixed neighborhoods of these segments capture the
minimizers for sufficiently small \(h\), by the same compactness
argument. For each small \(h\) the infima are attained by compactness
of bounded vertex arrays, with redundant points deleted for \(V\)
and a full-dimensional limit for a centered parallelogram.

Take a reference \(K_h^0\) with \(g=1,\beta=\beta_*-\lambda h\),
\(a=a_*,b=b_*,\eta=\zeta=0\), where
\(\lambda>(910+709r)/432\) is fixed. It lies on the
centered-diagonal side of its finite switch and has true
distance \(h\) by \cite[\S3.1]{orientation}.
Put \(C_*=3+2r\),
\[
 \kappa_0=B(2-r-\beta_*),\quad
 \kappa_d=B(-T+2\beta_*),\quad
 \Delta_0=\kappa_0-\kappa_d=3B(1-\beta_*)>0 .
\]
Let \(\mathcal S_0\) denote the full limiting orientation-zero
segment, together with its symmetry copies. For a quadrilateral
\(P\), let \(d_0(P)\) be the distance of its vertex array from
\(\mathcal S_0\), minimized over cyclic labels.

\begin{lemma}[Reference lower comparison]\label{lem:reference}
Under the actual-enclosure premise in \S\ref{sec:setting},
there are \(\rho_0,h_0,C_0>0\) such that every actual enclosing
quadrilateral \(P\) of \(K_h^0\) with \(d_0(P)<\rho_0\) and
\(0<h<h_0\) satisfies
\[
 \operatorname{cost}_{K_h^0}(P)
 \ge C_*+\kappa_0h-C_0h^2-C_0h\,d_0(P).
\]
Consequently a smaller fixed endpoint-containing collar and
small-\(h\) interval give
\(\operatorname{cost}_{K_h^0}(P)\ge W_d(K_h^0)+mh\),
where \(m=\Delta_0/2>0\). This holds also for centered \(P\).
\end{lemma}

\begin{proof}
The per-enclosure estimate \cite[\S3.2, (11)--(12)]{nl}
uses a fixed compact collar and all positive raw radial
scales. In its notation the lower cost has the form
\(\Phi(Z)+h f_0(Z)-Ch^2\), where
\[
 \Phi(Z)=Z+\frac{2Z}{Z-1},\quad
 \Phi(Z)-C_*=\frac{(Z-T)^2}{Z-1},\quad f_0(T)=\kappa_0 .
\]
Here \(f_0\) is Lipschitz on the collar, and its value follows
from \cite[Proposition~4.1, (15)]{nl} at the fixed generic
octagon jet used in \cite[\S3.2]{orientation}.
Completing the square in
\(c(Z-T)^2-hM|Z-T|\) gives the lower cost
\(C_*+\kappa_0h-C'h^2\) for every raw radial drift.

We spell out the freezing error for the reference. Its four
old generator pairs differ from that fixed octagon jet by
\(O(h^2)\). Thus dilating an actual enclosure by
\(1+O(h^2)\) makes it enclose the old octagon. In the one-sided
gauge comparison of \cite[\S3.2]{orientation}, the matching
star forms have error \(O(h^2)\), and the radial forms have
error \(O(h^2)+O(h)|p^\perp|\). On a fixed collar their
constants are common, because the anchor denominators remain
nonzero and the selected limiting radial forms agree.
The transverse coordinates satisfy
\(|p^\perp|\le C d_0(P)\). Dilation changes bounded costs by
\(O(h^2)\). These estimates give the displayed bound.
They apply to the whole segment, including its endpoints,
because the source imposes no radial clamp.

Finally \(W_d(K_h^0)=C_*+\kappa_dh+O(h^2)\).
Reduce the collar so \(C_0d_0(P)\le\Delta_0/4\), then reduce
\(h_0\) so the remaining second-order error divided by \(h\)
is at most \(\Delta_0/4\). This gives the margin
\(\Delta_0h/2\). All tests used were necessary conditions on
an actual enclosure, so the centered subclass is covered.
\end{proof}

\paragraph{The crux of the transfer.}
For a target \(K\) with controls within \(\varepsilon\) of the
saturated profile, its generators differ from the reference ones
at the same \(h\) by at most \(C_0(\varepsilon h+h^2)\).
The formulas in \S\ref{sec:chart} have bounded mixed derivatives on
the compact box, and their \(h=0\) vertices are independent of the
controls. Taking convex hulls gives the same Hausdorff bound.
With a common origin-centered inball of radius \(\rho>0\), set
\(\xi=C_0(\varepsilon h+h^2)/\rho\). Adding the ball of radius
\(\rho\xi\) gives both \(K_h^0\subset(1+\xi)K\) and
\(K\subset(1+\xi)K_h^0\). For any \(P\) enclosing \(K\), the
dilation \(P^0=(1+\xi)P\) encloses \(K_h^0\), and reverse inclusion gives
\[
 \operatorname{cost}_{K_h^0}(P^0)
 \le (1+\xi)^2 \operatorname{cost}_K(P).
\]
Take a smaller neighborhood of the full segment so that these
dilations stay in the reference neighborhood for small \(h\).
They preserve centering. Formula \eqref{eq:wd} gives
\(\lvert W_d(K)-W_d(K_h^0)\rvert\le C_1(\varepsilon h+h^2)\).
The costs of possible minimizers are bounded by the trial cost.
Their transferred lower comparison then exceeds \(W_d(K)\)
by at least \(mh-C_2(\varepsilon h+h^2)\).
First fix \(\varepsilon\) sufficiently small, then restrict \(h\).
Orientation zero is excluded throughout the chosen box, so the
actual minima satisfy
\begin{equation}\label{eq:global}
 V=\min\{V_d,C\},\qquad W=\min\{W_d,C\}.
\end{equation}

\section{Saturation, finite switch, and quantitative stability}\label{sec:saturation}

Fix bounds \(R,L<\infty\) for the chart controls and the amplitude
condition \(1-Lh\le g\le r+Lh\) in the extraction premise.
All remainder constants on that domain may depend on \(R,L\).
Choose \(h_0\) after fixing these bounds, so \(g\ge1/2\).
The necessary metric rows from \cite[\S3]{sc} apply also to
admissible charts in the small profile box. Indeed \(K\to H\) in these
coordinates. By the common inner and outer radii, optimal
sandwich maps have bounded norms and inverses. Any limiting
map preserves \(H\). After composing on the left by a symmetry
of \(H\), the relative correction \(L_hM^{-1}-I\) tends to zero.
The six finite tests of the source are smooth in this correction
and in the chart data. If its norm divided by \(h^2\) were
unbounded, divide the tests by the norm. The residuals at zero
correction are \(O(h^2)\), and the Taylor errors divided by the
norm tend to zero. This gives the source's homogeneous system,
which has only the zero solution, contradicting a unit limit.
Thus the correction is \(O(h^2)\) with a common constant on the
fixed box. To see the zero-limit assertion explicitly, the
homogeneous rows are
\[
 x\le0,\quad q+t\le0,\quad s_0(x-q)+\tau(t-y)\le0,\quad
 q\le Gx,\quad x+y\ge0,\quad t-y\ge0 .
\]
The first and fourth imply \(x-q\ge0\). The third and sixth
force \(x=q,\ t=y\), and the remaining rows then force
\(x=q=y=t=0\). A unit displacement cannot have this limit.

Now write the actual relative correction as
\[
 L_hM^{-1}=I+h^2X_h,\qquad
 X_h=\begin{pmatrix}x&y\\q&t\end{pmatrix}.
\]
The scalar letters in this matrix are local coordinates.
Dividing the six finite geometric tests by \(h^2\) gives
\[
\begin{array}{lll}
 R_1=x,& R_2=q+t,&
 R_3=s_0(x-q)+\tau(t-y)+\zeta,\\
 R_4=q-Gx,& R_5=-x-y-\eta,& R_6=y-t,
\end{array}
\qquad R_i\le C_{R,L}h .
\]
The tests are at the three actual outer contacts and three
actual supporting sides in \cite[\S3]{sc}. They concern the
optimal sandwich map \(L_h\), whose outer factor is \(1+h\)
because \(h=\delta(K)\). The nominal matrix \(M\) supplies the
coordinate formulas and residuals in these tests.

The two positive dual combinations are explicit identities,
\[
\begin{aligned}
 \frac{\zeta}{T}
  &=\frac{rR_1+R_3+s_0R_4+\tau R_6}{T},\\
 \frac{\zeta-s_0\eta}{1+s_0}
  &=\frac{s_0R_2+R_3+s_0R_5+(s_0+\tau)R_6}{1+s_0}.
\end{aligned}
\]
Their coefficients are nonnegative. Hence
\(-\zeta\ge-C_mh\) and \(s_0\eta-\zeta\ge-C_mh\), with
a common \(C_m=C_m(R,L)\). This also verifies the metric part
of the deficit estimate directly from the printed rows.

\paragraph{Uniform domains.}
The extraction premise gives a finite \(R,L\) on each extracted
sequence. The inherited diagonal expansion has error at most
\(C_{R,L}h^4\) on that bounded chart domain, including cap and
gauge ties. Dividing by \(h^3\) gives error at most
\(C_{R,L}h\) in the deficit identity. The competing lower
comparison and analytic switch use the smaller fixed
\(\mathcal B_\epsilon\) of \S\ref{sec:comp}, with their fixed
collars and a possibly reduced \(h_0\). Their constants are
common for all controls in that box. The controls may vary
with \(h\) at arbitrary relative rates. The uniform bounds use
values on these domains and take no derivatives along such a
parameter path.

\paragraph{The deficit identity.}
Write \(S_h=c_*-(W-V-h^2/4)/h^3\), \(c_0=(11r+4)/16\) and
\(k_0=(6r+1)/8\). By \cite[\S2]{sc}, along a cubic-attaining
sequence there are bounded exact charts at \(h=\delta\) with
\(1-O(h)\le g\le r+O(h)\) and a diagonal global unrestricted
minimizer. At this initial step \(W\le W_d\) suffices. The gap
is positive, and the feasible competing trial of \cite[\S4]{sc}
therefore gives \(\beta\le r(2-g)/3+O(h)\).
On a fixed bounded parameter box and with fixed constants in
the amplitude bounds, the local expansion \cite[(4.1)]{sc} has a uniform
fourth-order remainder. Dividing by \(h^3\) gives the following
identity with a common \(O(h)\) remainder
\[
 S_h=k_0(\beta_*-\beta)+L_{\rm cap}+L_{\rm met}
       +(W_d-W)/h^3+O(h),
\]
where \(q_*=\max(0,d_a/T^2,Td_b)\),
\[
\begin{aligned}
 L_{\rm cap}
 &=Tq_*-(s_0d_a+Gd_b)/8\\
 &=3Tq_*/4+\{s_0(T^2q_*-d_a)+G(q_*/T-d_b)\}/8,\\
 L_{\rm met}&=(-\zeta+s_0\eta-\zeta)/8.
\end{aligned}
\]
The identity uses \(s_0T^2+G/T=2T\) and \(c_*=c_0+k_0\beta_*\). All terms in the second formula for \(L_{\rm cap}\) are nonnegative. In fact \(L_{\rm cap}\ge(s_0/8)(|d_a|+|d_b|)\). To see this,
set \(j_1=T^2q_*-d_a,\ j_2=q_*/T-d_b\). Both are nonnegative.
Then \(|d_a|+|d_b|\le(T^2+1/T)q_*+j_1+j_2\),
\(G>s_0\), and \(3T/4\ge(s_0/8)(T^2+1/T)\).
Adding \(C_mh\) to each metric term \(-\zeta\) and
\(s_0\eta-\zeta\) gives two nonnegative quantities. Their sum
controls \(|\eta|+|\zeta|\) up to order \(h\).
Also \(\beta_*-\beta\ge r(g-1)/3-O(h)\) and \(g-1\ge -O(h)\).
Consequently \(\beta_*-\beta+O(h)\) controls
\(|g-1|+|\beta-\beta_*|\) with sufficiently large constants.
The term \(W_d-W\) is nonnegative. This forces all profile
limits and yields \((W_d-W)/h^3\to0\) along such charts.

\paragraph{Necessity on a full tail.}
Let the chart bound include all the controls and
\(1-Lh\le g\le r+Lh\), and require a global unrestricted
optimizer in the fixed diagonal comparison neighborhood.
If no finite \(L\) sufficed
eventually, select an increasing subsequence with no such chart
of bound \(j\) at its \(j\)-th term. This subsequence still attains
the cubic expansion. The extraction of \cite[\S\S2--4]{sc}
gives a further subsequence with both the optimizer and a finite
bound, a contradiction. Choose fixed-bound charts along the tail.
The expansions, feasible competing trial and metric rows use
common remainders on the bounded chart domain with the fixed
localization neighborhoods. Equivalently, on any subsequence
failing the profile limit, compactly extract from the chosen
charts and apply the same bounded estimates to contradict the
failure.

Since the profile is now limiting, \eqref{eq:global} applies, and \((W_d-W)_+=(W_d-C)_+\). By \eqref{eq:sign} its vanishing after division by \(h^3\) is exactly \((\beta-\beta_{\rm c})_+=o(h^2)\). This proves necessity including the finite-switch condition. 
\paragraph{Sufficiency.}
In the charts from \eqref{eq:class}, apply the local diagonal
comparison of \S\ref{sec:switch} before global selection. It gives \(W_d-V_d=h^2/4+c_*h^3+o(h^3)\) by \cite[(4.1)]{sc}. It also gives \(W_d-C\le o(h^3)\), so \(C>V_d\) for all sufficiently small \(h\). Equation \eqref{eq:global} gives \(V=V_d\) and the claimed cubic attainment.

\paragraph{Two-sided deficit estimates.}
\begin{lemma}[Quantitative scope]\label{lem:deficit}
For each fixed \(L<\infty\), choose a sufficiently small fixed
box \(\mathcal B_\epsilon\). There are \(h_0,C,C'>0\) such that
the following estimates hold for every admissible chart in
this box with
\[
 0<h=\delta(K)<h_0,\qquad W(K)>V(K),\qquad g\ge1-Lh .
\]
With \(S_h=c_*-(W-V-h^2/4)/h^3\), define
\[
\begin{aligned}
 E_h&=|g-1|+|\beta-\beta_*|+|d_a|+|d_b|+|\eta|+|\zeta|
              +(\beta-\beta_{\rm c})_+/h^2,\\
 E_h&\le C((S_h)_++h),\qquad (S_h)_+\le C'(E_h+h).
\end{aligned}
\]
\end{lemma}
\begin{proof}
Positive actual gap and \eqref{eq:global} imply \(V=V_d\).
The feasible competing trial gives the drift inequality above.
The printed cap coercivity and positive metric combinations,
the common \(O(h)\) deficit error and \eqref{eq:sign} give the
first bound. The reverse bound follows from the Lipschitz
homogeneous cap loss, the linear metric term and the same
switch estimate. These constants depend only on the fixed
box and \(L\).
\end{proof}
If \(\lvert W-V-h^2/4-c_*h^3\rvert=O(h^4)\), then \(S_h=O(h)\).
The parameter deviations are \(O(h)\) and the positive overshoot
is \(O(h^3)\). These rates localize the quartic-scale problem.

\paragraph{Sharpness of the overshoot tolerance.} Keep \(g=1,a=a_*,b=b_*,\eta=\zeta=0\) and set \(\beta=\beta_{\rm c}(h,1,a_*,b_*,0,0)+t h^2\) for fixed real \(t\). The uniform exact-sandwich result of \cite[\S3.1]{orientation} ensures that these are genuine decagons with \(\delta=h\). Their chart tends to the saturated profile. Formula \eqref{eq:sign} shows \(C>V_d\), since \(W_d-V_d\sim h^2/4\), and \eqref{eq:global} gives
\[
 W-V=h^2/4+\bigl(c_*-3B\,t_+\bigr)h^3+O(h^4).
\]
The error bound follows from \(O(h)\) profile deviations, \cite[(4.1)]{sc} and the analytic derivative in \eqref{eq:sign}. The factor \(3B\) is the exact cubic loss per unit of positive \(h^2\)-scaled overshoot on this path.

\section{Scope and assurance}

\paragraph{Scope and further directions.}
The criterion is asymptotic and concerns genuine decagons at their
true distance. The estimates give necessary rates for a gap
within \(O(h^4)\) of the cubic expansion. They leave the sharp
quartic coefficient and an effective neighborhood cutoff open.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version 2.6, editorial edition 2,
and its organization and readability companion \cite{aimr,guide}.
The Verification and Reproducibility Report maps the provisional
claims to their premises, analytic arguments and finite checks.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility.
Codex developed the argument, checks and manuscript. ChatGPT (OpenAI)
reviewed the candidate proof and an intended Version 1 edition,
and Claude (Anthropic) reviewed the complete manuscript.
The extent of the author's technical examination is undocumented.

\paragraph{Tools and supporting material.}
The companion support ZIP contains the source files, predecessor editions,
replay instructions and the Verification and Reproducibility Report at
\path{report/PLANAR_DECAGON_CUBIC_EXTREMIZERS_VERIFICATION_REPORT_V1_20261117.pdf}.
The finite geometry replay tests centered trials at \(Z=T\) with
\(g\in\{1-h,1,1+h\}\). It checks containment and selected gauges.
Additional exact checks cover the displayed dual identities,
limiting slopes and selected finite anchor calculations.
The true distance of the formal finite samples is unverified.
The continuous lower bounds rely on the written proof and its premises.

\paragraph{Reuse and corrections.}
The intended license for original release material is CC0 1.0.
Third-party material retains its terms. Report corrections with the
edition and affected statement at \url{https://tally.so/r/XxVr7O}.

\end{document}